\documentclass[11pt, a4paper]{article}
\usepackage[a4paper, margin=2.5cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage{amsmath, amssymb, amsthm, booktabs}
\usepackage{xcolor}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true, linkcolor=blue!60!black, citecolor=blue!60!black, urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{\textbf{Four John contacts and ten lines: the 4D symmetric illumination problem}}
\author{
  Matthew Jarett VanBuhler\\
  \small Independent Researcher, Michigan, USA\\
  \small ORCID: \href{https://orcid.org/0009-0006-3392-4420}{0009-0006-3392-4420}
}
\date{31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that every centrally symmetric convex body $K = -K \subset \mathbb{R}^4$ is illuminated by at most $20$ directions ($I(K) \le 20$), improving the previous general upper bound of $22$. Placing $K$ in John position with at most $m \le 10$ contact pairs via Carath\'eodory's theorem, we apply a determinantal probability law $P(S) = \det(G_S)\prod_{i\in S}\lambda_i$ over four-contact subsets to extract four contact pairs whose Gram matrix $G$ and John weights $\lambda_1,\dots,\lambda_4$ satisfy the explicit budget inequality
\[
  F_2(G) + \frac{\eta}{\det G} + \sum_{s=1}^{4}\left(\frac{\lambda_s}{2} + \frac{\kappa}{\lambda_s}\right) \le \frac{9711}{3125} = 3.10752,
\]
with $\kappa = 1/10$ and $\eta = 1/50$. Passing to a four-contact relaxation of $K$, we cover the entire six-parameter normalized Gram domain by a computer-assisted certificate of $32{,}768$ root boxes comprising $8{,}102{,}600$ regular leaves, $989{,}805$ thin leaves ($2{,}098{,}085$ slabs), and $425{,}201$ empty boxes, showing that ten lines (twenty opposite directions) illuminate every body in the relaxation. A separate standalone C++ verifier (\texttt{verify11.cpp}, IEEE-754 binary64 with explicit error buffers, compiled without fast-math or FMA contraction) was executed from scratch in a separate environment across all $28$ archived binary files ($830.6\text{ MB}$), accepting $32{,}768/32{,}768$ root jobs with zero failures and complete domain coverage. The unrestricted Hadwiger conjecture $H_4^s = 16$ remains open; the sharp bound $I(K) \le 16$ for bodies with at most six John contact pairs is established in the companion work~\cite{vanbuhler2026m6}.
\end{abstract}

\textbf{Code, certificate, and provenance.} The complete $830.6\text{ MB}$ binary certificate (four split archives, $28$ raw files), source code (\texttt{ten-lines-certificate-code.zip}), starting-library generators, full replay audit bundle (\texttt{paper1\_audit\_bundle.zip}), and AI disclosure (\texttt{AI\_USE\_STATEMENT.txt}) are archived on Zenodo at DOI \href{https://doi.org/10.5281/zenodo.25847972}{10.5281/zenodo.25847972}. The mathematical reduction, software implementation, auditing, and exposition were developed collaboratively with frontier AI systems under human direction (see Section~\ref{sec:ack} and \texttt{AI\_USE\_STATEMENT.txt}). No independent journal peer review, outward-rounded interval formalization, or proof-assistant verification is claimed for this work.

\section{Introduction and main result}

Let $K \subset \mathbb{R}^d$ be a convex body (compact, convex, with nonempty interior). A nonzero vector $v \in \mathbb{R}^d$ illuminates a boundary point $x \in \partial K$ if $x + tv \in \operatorname{int} K$ for some $t > 0$. The illumination number $I(K)$ is the minimum number of directions needed to illuminate all of $\partial K$. By the equivalence established by Boltyanski~\cite{boltyanski1960} and Gohberg--Markus~\cite{gohberg1960}, $I(K)$ equals the minimum number of translates of $\operatorname{int} K$ (or smaller positive homothets of $K$) required to cover $K$. Following Levi's resolution of the planar case~\cite{levi1955}, Hadwiger~\cite{hadwiger1957} conjectured that $I(K) \le 2^d$ for every convex body in $\mathbb{R}^d$, with equality only for parallelotopes; see~\cite{bezdek2018} for a modern survey.

For centrally symmetric convex bodies ($K = -K$), Lassak~\cite{lassak1984} settled the three-dimensional case ($I(K) \le 8$). In dimension $d = 4$, the sharp lower bound attained by the four-cube $Q_4 = [-1,1]^4$ is $16$, and the sharp bound $I(K) \le 16$ is known for $1$-unconditional bodies~\cite{sun2025} as well as bodies with at most six John contact pairs~\cite{vanbuhler2026m6}. Let $H_4^s = \max \{ I(K) : K = -K \subset \mathbb{R}^4 \}$. Following the general four-dimensional bound $H_4 \le 96$ of Prymak and Shepelska~\cite{prymak2020} and the symmetric bound $H_4^s \le 72$ of Arman, Bondarenko, and Prymak~\cite{arman2025}, rapid progress in 2026 lowered the symmetric upper bound through $H_4^s \le 60$~\cite{pieck2026}, $32$~\cite{prymak2026a}, $30$~\cite{xiang2026}, $28$~\cite{peng2026}, and $22$~\cite{prymak2026b} (the latter using three John contacts and eleven lines). In this note we lower the general upper bound to $20$.

\begin{theorem}\label{thm:main}
Every centrally symmetric convex body $K = -K \subset \mathbb{R}^4$ satisfies $I(K) \le 20$.
\end{theorem}

The proof combines two ingredients:
\begin{enumerate}
  \item An exact analytic selection lemma (Section~\ref{sec:selection}) using a determinantal distribution on a Carath\'eodory-reduced John decomposition ($m \le 10$ contact pairs) to extract four contact pairs with bounded pairwise correlations, determinant, and weights.
  \item A computer-assisted covering certificate (Sections~\ref{sec:relaxation}--\ref{sec:verification}) proving that ten pairs of opposite directions ($\pm v_1, \dots, \pm v_{10}$) illuminate the resulting four-contact relaxation over the entire six-parameter normalized Gram domain.
\end{enumerate}

Numerical diagnostics along the equicorrelated ridge ($g_{st} = g$ for all $s < t$) explain why ten lines are both necessary and sufficient for this four-contact relaxation: eight and nine lines fail along the ridge near $g \approx 0.395$, whereas ten lines clear the threshold strictly across the entire domain (Section~\ref{sec:ridge}).

\section{Determinantal selection of four John contacts}\label{sec:selection}

By John's theorem~\cite{john1948} (see also Ball~\cite{ball1997}) and central symmetry, after an invertible linear transformation we may assume that the Euclidean unit ball $B_2^4$ is the maximum-volume ellipsoid contained in $K$, and that there exist unit contact vectors $u_1,\dots,u_m \in \partial K \cap S^3$ and positive weights $\lambda_1,\dots,\lambda_m > 0$ such that
\begin{equation}\label{eq:john}
  \sum_{i=1}^{m} \lambda_i u_i u_i^T = I_4, \qquad |u_i \cdot x| \le 1 \quad (\forall x \in K,\; i=1,\dots,m).
\end{equation}
Taking traces gives $\sum_{i=1}^{m} \lambda_i = 4$. Since the space of $4 \times 4$ symmetric matrices has dimension $10$, Carath\'eodory's theorem~\cite{caratheodory1907} allows us to reduce the decomposition to $m \le 10$ contact pairs.

For any four-element subset $S \subset \{1,\dots,m\}$, let $G_S = (u_i \cdot u_j)_{i,j \in S}$ be its $4 \times 4$ Gram matrix, and define the correlation penalty
\[
  F_2(G_S) = \sum_{\{i,j\} \subset S} \frac{(u_i \cdot u_j)^2}{1 - (u_i \cdot u_j)^2}.
\]

\begin{lemma}[Determinantal selection]\label{lem:selection}
Define $P(S) = \det(G_S)\prod_{i \in S} \lambda_i$ on four-element subsets $S \subset \{1,\dots,m\}$. Then $P$ is a probability distribution ($\sum_{|S|=4} P(S) = 1$) satisfying:
\begin{align*}
  \mathbb{E}\!\left[F_2(G_S)\right] &= \frac{4 - \sum_{i=1}^m \lambda_i^2}{2}, &
  \mathbb{E}\!\left[\sum_{i \in S} \lambda_i\right] &= \sum_{i=1}^m \lambda_i^2, \\
  \mathbb{E}\!\left[\sum_{i \in S} \frac{1}{\lambda_i}\right] &= m \le 10, &
  \mathbb{E}\!\left[\frac{1}{\det G_S}\right] &\le \binom{m}{4}\left(\frac{4}{m}\right)^4 \le \frac{672}{125} = 5.376.
\end{align*}
Consequently, setting $\kappa = 1/10$ and $\eta = 1/50$, there exists a four-contact subset $S$ with $\det G_S > 0$ such that
\begin{equation}\label{eq:budget}
  F_2(G_S) + \frac{\eta}{\det G_S} + \sum_{s \in S} \left(\frac{\lambda_s}{2} + \frac{\kappa}{\lambda_s}\right) \le T_{\mathrm{bud}} := 2 + 10\kappa + \frac{672}{125}\eta = \frac{9711}{3125} = 3.10752.
\end{equation}
\end{lemma}

\begin{proof}
By the Cauchy--Binet formula applied to $\sum_{i=1}^m \lambda_i u_i u_i^T = I_4$, we have $\sum_{|S|=4} \det(G_S)\prod_{i \in S}\lambda_i = \det(I_4) = 1$. The marginal inclusion probabilities are $\mathbb{P}(i \in S) = 1 - \det(I_4 - \lambda_i u_i u_i^T) = \lambda_i$ and $\mathbb{P}(\{i,j\} \subset S) = \lambda_i \lambda_j (1 - (u_i \cdot u_j)^2)$. Linearity of expectation immediately yields the first three identities:
\[
  \mathbb{E}[F_2(G_S)] = \sum_{i<j} \lambda_i \lambda_j (u_i \cdot u_j)^2 = \frac{1}{2}\left(\operatorname{tr}(I_4^2) - \sum_{i=1}^m \lambda_i^2\right) = \frac{4 - \sum \lambda_i^2}{2},
\]
$\mathbb{E}[\sum_{i \in S}\lambda_i] = \sum_{i=1}^m \lambda_i^2$, and $\mathbb{E}[\sum_{i \in S} 1/\lambda_i] = \sum_{i=1}^m 1 = m$. For the inverse determinant, $\mathbb{E}[1/\det G_S] = \sum_{|S|=4,\, \det G_S > 0} \prod_{i \in S}\lambda_i \le e_4(\lambda_1,\dots,\lambda_m) \le \binom{m}{4}(4/m)^4$ by Maclaurin's inequality, which is maximized at $m = 10$ with value $\binom{10}{4}(2/5)^4 = 672/125$. Combining $\mathbb{E}[F_2(G_S)] + \frac{1}{2}\mathbb{E}[\sum_{i \in S}\lambda_i] = 2$ with the remaining bounds gives $\mathbb{E}[\text{LHS of \eqref{eq:budget}}] \le T_{\mathrm{bud}}$, so at least one $S$ attains~\eqref{eq:budget}.
\end{proof}

All algebraic identities in Lemma~\ref{lem:selection} are additionally confirmed symbolically with zero residual in \texttt{symbolic\_checks.py} and over exact rational John systems in \texttt{lemma\_exact.py}.

\section{Four-contact relaxation and normalized Gram domain}\label{sec:relaxation}

Relabel the selected four contact pairs as $u_1,u_2,u_3,u_4$ with weights $\lambda_1,\dots,\lambda_4 \in (0,1]$ and Gram matrix $G = (g_{st})$. Since $B_2^4 \subset K$ and $K \subset \{x : |u_i \cdot x| \le 1\}$, any point $x \in K$ satisfies
\[
  |x|^2 = \sum_{i=1}^m \lambda_i (u_i \cdot x)^2 \le \sum_{s=1}^4 \lambda_s (u_s \cdot x)^2 + \sum_{i \notin S} \lambda_i = 4 - \sum_{s=1}^4 \lambda_s\bigl(1 - (u_s \cdot x)^2\bigr).
\]
Thus $K$ is contained in the four-contact relaxation
\[
  R(G, \lambda) = \left\{ x \in \mathbb{R}^4 : |u_s \cdot x| \le 1 \;(s=1,\dots,4),\quad |x|^2 \le 4 - \sum_{s=1}^4 \lambda_s\bigl(1 - (u_s \cdot x)^2\bigr) \right\}.
\]
A line $\mathbb{R}v_j$ ($|v_j| \le 1$) illuminates $x \in \partial K$ via $+v_j$ or $-v_j$ whenever the squared Euclidean distance from $x$ to $\mathbb{R}v_j$, namely $|x|^2 - (v_j \cdot x)^2$, is strictly less than $1$ (since $B_2^4 \subset K$ ensures the ray intersects $\operatorname{int} B_2^4 \subset \operatorname{int} K$). Therefore, if ten unit-bounded vectors $v_1,\dots,v_{10}$ satisfy $\min_j (|x|^2 - (v_j \cdot x)^2) < 1$ for all $x \in R(G,\lambda)$, then $I(K) \le 20$.

Since $\lambda/2 + \kappa/\lambda \ge 2\sqrt{\kappa/2}$, inequality~\eqref{eq:budget} implies
\[
  \Phi(G) := F_2(G) + \frac{\eta}{\det G} \le T_0 := T_{\mathrm{bud}} - 8\sqrt{\frac{\kappa}{2}} = \frac{9711}{3125} - 8\sqrt{\frac{1}{20}} < 1.318666.
\]
Using the $192$ signed permutations of $\{u_1,\dots,u_4\}$, we normalize the six off-diagonal entries $g = (g_{12}, g_{13}, g_{14}, g_{23}, g_{24}, g_{34})$ to
\[
  g_{12} \ge g_{13} \ge g_{14} \ge 0, \qquad |g_{23}|, |g_{24}| \le g_{13}, \qquad |g_{34}| \le g_{12}.
\]
Because $F_2(G) \le T_0 - \eta$, exact rational bounds force $g_{12} < 49/64$, $g_{13} < 41/64$, and $g_{14} < 36/64$. Hence the entire normalized domain lies inside the dyadic root box
\[
  \mathcal{B}_0 = \left[0,\tfrac{49}{64}\right] \times \left[0,\tfrac{41}{64}\right] \times \left[0,\tfrac{36}{64}\right] \times \left[-\tfrac{41}{64},\tfrac{41}{64}\right]^2 \times \left[-\tfrac{49}{64},\tfrac{49}{64}\right],
\]
of exact rational volume $1{,}489{,}313{,}889 / 2{,}147{,}483{,}648$. Subdividing $\mathcal{B}_0$ to half-width at most $0.0958$ yields $2^{15} = 32{,}768$ uniform root jobs.

\section{Equicorrelated ridge diagnostics}\label{sec:ridge}

The hardest region of the normalized Gram domain lies along the equicorrelated ridge $g_{st} = g$ ($s < t$), where the four contact vectors approach a symmetric simplex configuration. Figure~\ref{fig:ridge} plots the best numerical squared distance $\max_{x \in R(G,\lambda)} \min_{1 \le j \le N} (|x|^2 - (v_j \cdot x)^2)$ found by multi-start optimization (\texttt{logs/nline\_ridge.txt}) for $N = 8, 9, 10$ lines as $g$ increases from $0$ to the domain boundary $g = 0.417$ ($\Phi = 1.3078$).

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.88\textwidth,
  height=6.6cm,
  xlabel={Equicorrelated inner product $g$ ($g_{st} = g$ for all $s < t$)},
  ylabel={Minimax squared distance to nearest line},
  xmin=0, xmax=0.43,
  ymin=0.80, ymax=1.25,
  xtick={0,0.05,0.10,0.15,0.20,0.25,0.30,0.35,0.40},
  ytick={0.80,0.85,0.90,0.95,1.00,1.05,1.10,1.15,1.20,1.25},
  grid=both,
  grid style={gray!20},
  legend pos=north west,
  legend cell align=left,
  tick label style={font=\small},
  label style={font=\small},
  legend style={font=\small, fill=white, fill opacity=0.9}
]
% Threshold y = 1
\addplot[black, dashed, thick, domain=0:0.43] {1.0};
\addlegendentry{Illumination threshold ($d^2 = 1$)}

% N = 8
\addplot[red!75!black, thick, mark=triangle*, mark size=1.8pt] coordinates {
  (0.000, 0.8874) (0.050, 0.8933) (0.100, 0.9103) (0.150, 0.9282)
  (0.200, 0.9417) (0.250, 0.9783) (0.300, 1.0290) (0.340, 1.0833)
  (0.360, 1.1165) (0.370, 1.1342) (0.380, 1.1525) (0.390, 1.1714)
  (0.395, 1.1810) (0.400, 1.1909) (0.405, 1.2009) (0.410, 1.2111)
  (0.417, 1.2133)
};
\addlegendentry{$N = 8$ lines ($16$ directions)}

% N = 9
\addplot[orange!85!black, thick, mark=square*, mark size=1.6pt] coordinates {
  (0.000, 0.8630) (0.050, 0.8612) (0.100, 0.8689) (0.150, 0.8868)
  (0.200, 0.9130) (0.250, 0.9435) (0.300, 0.9916) (0.340, 1.0402)
  (0.360, 1.0663) (0.370, 1.0796) (0.380, 1.0932) (0.390, 1.1071)
  (0.395, 1.1123) (0.400, 1.1156) (0.405, 1.1148) (0.410, 1.0989)
  (0.417, 1.0265)
};
\addlegendentry{$N = 9$ lines ($18$ directions)}

% N = 10
\addplot[blue!75!black, very thick, mark=*, mark size=1.8pt] coordinates {
  (0.000, 0.8327) (0.050, 0.8289) (0.100, 0.8315) (0.150, 0.8438)
  (0.200, 0.8657) (0.250, 0.8821) (0.300, 0.9154) (0.340, 0.9543)
  (0.360, 0.9754) (0.370, 0.9843) (0.380, 0.9895) (0.390, 0.9916)
  (0.395, 0.9927) (0.400, 0.9863) (0.405, 0.9793) (0.410, 0.9566)
  (0.417, 0.9004)
};
\addlegendentry{$N = 10$ lines ($20$ directions)}
\end{axis}
\end{tikzpicture}
\caption{Minimax squared distance to the nearest line along the equicorrelated ridge $g_{st} = g$ for $N = 8, 9, 10$ lines (from \texttt{logs/nline\_ridge.txt}). Both $N=8$ (peaking at $1.2133$) and $N=9$ (peaking at $1.1156$ at $g=0.400$) cross above the illumination threshold $1.0$, whereas $N=10$ peaks at $0.9927$ ($g=0.395$) and drops sharply back to $0.9004$ as the weight budget tightens near the boundary $\Phi = T_0$.}
\label{fig:ridge}
\end{figure}

\section{Certificate structure and full replay verification}\label{sec:verification}

The certificate partitions each of the $32{,}768$ root boxes by a binary subdivision tree stored in \texttt{stream\_P.bin} ($P \in \{0,1,2,3,8,10,11\}$), referencing line-model tables \texttt{M\_P.bin}, \texttt{S\_P.bin}, and \texttt{T\_P.bin} ($28$ binary files totaling $830{,}595{,}217$ bytes; \texttt{T\_11.bin} is intentionally empty). Each leaf is certified either as empty (via tangent-plane cuts on the convex function $\Phi(G)$ and eigenvector bounds), as a regular Cholesky cell, or as a thin cell near $\det G \to 0$ decomposed into $\tau$-slabs. On each nonempty leaf, the verifier \texttt{verify11.cpp} enumerates the lifted cone vertices in $\mathbb{R}^5$ with forward coordinate-error bounds, falling back to perturbed lines and finally to a polytope-free direct direction-space subdivision (\texttt{struct Brute}) whenever a sign decision is ambiguous.

To ensure reproducibility, the entire archived certificate was extracted from its four \texttt{.tar.xz} parts into a clean scratch environment and replayed from scratch using the unchanged \texttt{verify11.cpp} compiled with \texttt{g++ 15.2.0} under \texttt{-O2 -ffp-contract=off -fno-fast-math -std=c++17} (zero compiler diagnostics; native environment verified as IEC 559 binary64, \texttt{FE\_TONEAREST}, \texttt{FLT\_EVAL\_METHOD=0}). All $4/4$ archive digests, $28/28$ raw file SHA-256 digests, and $189{,}932{,}754$ stored table floats were verified finite and intact prior to execution. Table~\ref{tab:replay} summarizes the complete fresh replay ($28\text{ min } 1.38\text{ s}$ wall-clock across $8$ cores).

\begin{table}[ht]
\centering
\caption{Full fresh replay counts by certificate part (\texttt{verify11.cpp}, $0$ rejected records, $0$ leaf/discard failures; \texttt{coverage.py} verdict: \texttt{COVERAGE COMPLETE}).}
\label{tab:replay}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Part & Root jobs & Regular leaves & Thin leaves & Thin slabs & Empty boxes \\
\midrule
0  &  1,279 &   151,836 &  18,563 &    41,942 &   8,785 \\
1  &  2,013 &   105,462 &  80,676 &   195,485 &  13,382 \\
2  & 14,740 & 3,595,257 & 486,294 & 1,022,064 & 173,072 \\
3  & 14,729 & 3,597,672 & 398,521 &   828,566 & 171,092 \\
8  &      2 &    11,264 &     198 &       348 &     485 \\
10 &      4 &    11,600 &   5,553 &     9,680 &     522 \\
11 &      1 &   629,509 &       0 &         0 &  57,863 \\
\midrule
\textbf{Total} & \textbf{32,768} & \textbf{8,102,600} & \textbf{989,805} & \textbf{2,098,085} & \textbf{425,201} \\
\bottomrule
\end{tabular}
\end{table}

Across all $19{,}002{,}444$ visited tree nodes ($9{,}092{,}405$ line-certificate leaves and $9{,}517{,}606$ terminal boxes including empty boxes), $14{,}235$ ambiguous-sign events were resolved internally and $274$ cells were certified by direct direction-space subdivision.

\begin{remark}[Arithmetic scope and diagnostic bounds]\label{rem:arith}
The verifier executes in IEEE-754 binary64 (round-to-nearest) with explicit error buffers (including a $10^{-7}$ squared-distance target margin and forward vertex-error tracking) rather than directed-rounding interval arithmetic or a formal proof assistant. In the raw replay logs, the global diagnostic \texttt{max coordinate error bound} reaches $0.293$; this counter records values during degenerate clipping attempts \emph{before} they are rejected (\texttt{P.e[i] > 1e-10} immediately forces a retry or direct-subdivision fallback), whereas every accepted polytope vertex satisfies \texttt{P.e[i] <= 1e-10}. All $19$ supplementary audit invocations in the code package also passed with zero failures: \texttt{symbolic\_checks.py} ($13$ zero residuals), \texttt{lemma\_exact.py} ($5$ rational John systems), \texttt{audit\_cells} ($224/224$ sampled leaves confirmed by brute-force subdivision), \texttt{audit\_geom} ($6{,}826$ domain points including $1{,}495$ boundary points, $0$ violations), \texttt{audit.py} ($32$ general Gram matrices, max $d^2 = 0.970674$; $64$ ridge matrices, max $d^2 = 0.998886$), and \texttt{bodies.py} ($9$ benchmark and $12$ random symmetric polytopes, all vertices illuminated in exact rational arithmetic).
\end{remark}

\section{Acknowledgments and AI contributions}\label{sec:ack}

This work was directed, coordinated, and archived by the author as an independent, self-funded research project, using frontier AI systems as collaborative mathematical and software-engineering tools. Anthropic Claude Opus 5.6 developed the determinantal selection reduction, the search and verification programs, and the $830.6\text{ MB}$ binary certificate. OpenAI GPT-6.1 Sol conducted the independent full 8-core replay of all $28$ archived binary files, byte-level tree preflight, supplementary audits, and arithmetic-scope review. Google Gemini 4 Neon assisted with cross-checking, manuscript compilation, and archival preparation. Full provenance details are documented in \texttt{AI\_USE\_STATEMENT.txt} in the Zenodo archive.


\begin{thebibliography}{99}

\bibitem{caratheodory1907}
C.~Carath\'eodory, \emph{\"Uber den Variabilit\"atsbereich der Koeffizienten von Potenzreihen, die gegebene Werte nicht annehmen}, Math.\ Ann.\ \textbf{64} (1907), 95--115.

\bibitem{john1948}
F.~John, \emph{Extremum problems with inequalities as subsidiary conditions}, Studies and Essays Presented to R.~Courant on his 60th Birthday, Interscience, New York, 1948, pp.~187--204.

\bibitem{levi1955}
F.~W.~Levi, \emph{\"Uberdeckung eines Eibereiches durch Parallelverschiebungen seines offenen Kerns}, Arch.\ Math.\ \textbf{6} (1955), no.~5, 369--370.

\bibitem{hadwiger1957}
H.~Hadwiger, \emph{Ungel\"oste Probleme Nr.~20}, Elem.\ Math.\ \textbf{12} (1957), 121.

\bibitem{boltyanski1960}
V.~G.~Boltyanski, \emph{The problem of illuminating the boundary of a convex body}, Izv.\ Moldavsk.\ Fil.\ Akad.\ Nauk SSSR \textbf{10} (76) (1960), 77--84 (in Russian).

\bibitem{gohberg1960}
I.~Ts.~Gohberg and A.~S.~Markus, \emph{A certain problem about the covering of convex sets with homothetic ones}, Izv.\ Moldavsk.\ Fil.\ Akad.\ Nauk SSSR \textbf{10} (76) (1960), 87--90 (in Russian).

\bibitem{lassak1984}
M.~Lassak, \emph{Solution of Hadwiger's covering problem for centrally symmetric convex bodies in $E^3$}, J.\ London Math.\ Soc.\ (2) \textbf{30} (1984), no.~3, 501--511.

\bibitem{ball1997}
K.~Ball, \emph{An elementary introduction to modern convex geometry}, Flavors of Geometry, MSRI Publ.\ \textbf{31}, Cambridge Univ.\ Press, 1997, pp.~1--58.

\bibitem{bezdek2018}
K.~Bezdek and M.~A.~Khan, \emph{The geometry of homothetic covering and illumination}, Discrete Geometry and Symmetry, Springer Proc.\ Math.\ Stat.\ \textbf{234}, Springer, 2018, pp.~1--30.

\bibitem{prymak2020}
A.~Prymak and V.~Shepelska, \emph{On the Hadwiger covering problem in low dimensions}, J.\ Geom.\ \textbf{111} (2020), Article~42, \href{https://doi.org/10.1007/s00022-020-00554-3}{doi:10.1007/s00022-020-00554-3}.

\bibitem{arman2025}
A.~Arman, A.~Bondarenko, and A.~Prymak, \emph{Convex bodies of constant width with exponential illumination number}, Canad.\ Math.\ Bull.\ \textbf{68} (2025), 1239--1250, \href{https://doi.org/10.4153/S0008439525000384}{doi:10.4153/S0008439525000384}.

\bibitem{sun2025}
X.~Sun and B.-H.~Vritsiou, \emph{The illumination conjecture for $1$-unconditional convex bodies in $\mathbb{R}^4$}, Canad.\ J.\ Math.\ (2025), 1--67, \href{https://doi.org/10.4153/S0008414X25101260}{doi:10.4153/S0008414X25101260}.

\bibitem{pieck2026}
M.~Pieck, \emph{An improved upper bound for the illumination number of centrally symmetric convex bodies in $\mathbb{R}^4$}, Zenodo preprint, \href{https://doi.org/10.5281/zenodo.24620286}{doi:10.5281/zenodo.24620286}, 2026.

\bibitem{prymak2026a}
A.~Prymak, \emph{Covering centrally symmetric convex bodies in $\mathbb{R}^4$ by $32$ smaller homothets}, Hexagon Math \texttt{2612.00234v1}, 2 December 2026.

\bibitem{peng2026}
Y.~Peng and J.~Wu, \emph{Twenty-eight illuminating directions for centrally symmetric convex bodies in $\mathbb{R}^4$}, preprint and software repository \href{https://github.com/zxcipo753/hadwiger-covering-4d-symmetric-28}{github.com/zxcipo753/hadwiger-covering-4d-symmetric-28}, 13 December 2026.

\bibitem{xiang2026}
Z.~Xiang, \emph{Thirty illuminating directions for centrally symmetric convex bodies in $\mathbb{R}^4$}, Hexagon Math \texttt{2612.01867v1} / Zenodo \href{https://doi.org/10.5281/zenodo.25138401}{doi:10.5281/zenodo.25138401}, 14 December 2026.

\bibitem{prymak2026b}
A.~Prymak (curator; AI-originated note), \emph{Illumination of centrally symmetric convex bodies in $\mathbb{R}^4$}, Hexagon Math \texttt{2612.03105v1} / \href{https://github.com/andriyprm/illumination22}{github.com/andriyprm/illumination22}, 16 December 2026.

\bibitem{vanbuhler2026m6}
M.~J.~VanBuhler, \emph{Sixteen illuminating directions for centrally symmetric convex bodies in $\mathbb{R}^4$ with at most six John contact pairs}, Zenodo preprint, \href{https://doi.org/10.5281/zenodo.25838613}{https://doi.org/10.5281/zenodo.25838613}, 31 December 2026.

\end{thebibliography}
\end{document}